\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,hyperfootnotes=false]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{plain}
\newtheorem*{claim}{Claim}

\newcommand{\FV}{\mathcal{F}_{V}}
\newcommand{\FE}{\mathcal{F}_{E}}
\newcommand{\FVE}{\mathcal{F}_{V\!E}}

\title{The graph grabbing game on totally-weighted odd cycles}
\author{Jun Kawakami\thanks{Master's Program in Computer Science, Degree Programs in Systems and Information Engineering, Graduate School of Science and Technology, University of Tsukuba, Tsukuba, Ibaraki, Japan.\\
E-mail: \texttt{s2620605@u.tsukuba.ac.jp}}
\and
Yoshio Sano\thanks{Department of Computer Science, Institute of Systems and Information Engineering, University of Tsukuba, Tsukuba, Ibaraki, Japan.
E-mail: \texttt{sano@cs.tsukuba.ac.jp}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
The graph grabbing game is played by two players, Alice and Bob, on a connected graph whose vertices and edges have nonnegative weights.
Starting with Alice, they alternately remove a non-cut vertex of the current graph, and the player who removes a vertex gains its weight together with the weights of the remaining edges incident to it.
Matsumoto, Moriyama, and Ota conjectured that if Alice can gain at least half of the total weight for every vertex-weight function and for every edge-weight function of a graph, then the same holds for every total-weight function.
We disprove this conjecture.
For every odd $n\ge5$, we give a total-weight function of the cycle $C_n$ with total weight $3$ for which Alice gains only $1$ under optimal play.
Together with known results, this shows that $C_5$, $C_7$, $C_9$, $C_{11}$, and $C_{13}$ are counterexamples, and that Alice can gain at least half of the total weight of $C_n$ for every total-weight function if and only if $n\in\{3,4\}$.
We also show that, for every odd $n\ge5$, Alice can gain at least one third of the total weight of $C_n$ for every total-weight function.
This shows that the ratio $1/3$ in our example is best possible.
\end{abstract}



\section{Introduction}\label{sec:intro}

All graphs in this paper are finite and simple.
A vertex $v$ of a connected graph $G$ is a \emph{cut vertex} if $G-v$ is disconnected.
A \emph{total-weight function} of $G$ is a map $w\colon V(G)\cup E(G)\to\mathbb{R}_{\ge0}$, and $w(G)$ denotes the sum of $w(x)$ over all $x\in V(G)\cup E(G)$.
If $w$ vanishes on $E(G)$ (resp.\ on $V(G)$), then $w$ is a \emph{vertex-weight function} (resp.\ an \emph{edge-weight function}).

The \emph{graph grabbing game} on $(G,w)$, where $G$ is connected, is played by two players, Alice and Bob~\cite{MMO2022}.
Starting with Alice, they alternately remove a non-cut vertex $v$ of the current graph $H$, and the player who removes $v$ gains
\[
   w(v)+\sum_{f\in E(H),\ v\in f}w(f).
\]
The game ends when no vertex is left; in particular, the last remaining vertex may always be removed.
Alice \emph{wins} if her total gain is at least $w(G)/2$.
Let $a(G,w)$ be the largest total gain that Alice can guarantee.
Thus Alice has a winning strategy if and only if $a(G,w)\ge w(G)/2$.

The game with vertex-weight functions was introduced by Winkler~\cite{Winkler2003} and has been studied for cycles~\cite{CKMSV2010,KMU2011}, trees~\cite{MW2011,SS2012}, blow-ups of trees and cycles~\cite{BK2023}, and other graphs or restricted weights~\cite{DEM2024,EEM2018,EC2019}.
Let $\FV$, $\FE$, and $\FVE$ be the classes of connected graphs $G$ such that $a(G,w)\ge w(G)/2$ for every vertex-weight function, every edge-weight function, and every total-weight function $w$ of $G$, respectively.
Clearly $\FVE\subseteq\FV\cap\FE$.

\begin{conjecture}[{\cite[Conjecture~4]{MMO2022}}]\label{conj:MMO}
$\FV\cap\FE=\FVE$.
\end{conjecture}

The conjecture holds for complete graphs, trees, and complete bipartite graphs~\cite[Section~4]{MMO2022}.
Let $C_n$ be the cycle of length $n$, and let $g(n)$ be the largest constant $c$ such that $a(C_n,w)\ge c\,w(C_n)$ for every vertex-weight function $w$ of $C_n$.
Then $g(n)=1/2$ if $n$ is even or $n\le13$, and $g(n)=4/9$ otherwise~\cite[Theorem~2]{CKMSV2010} (see also~\cite{KMU2011}).
Hence $C_n\in\FV$ if and only if $n$ is even or $n\le13$.
Moreover, $C_n\in\FE$ for every odd $n$~\cite[Section~1.2]{MMO2022}, while $C_n\notin\FE$ for every even $n\ge6$ and $C_3,C_4\in\FVE$~\cite[Section~4]{MMO2022}.
Therefore $C_n\in\FV\cap\FE$ if and only if $n\in\{3,4,5,7,9,11,13\}$, and the question whether $C_n\in\FVE$ for $n\in\{5,7,9,11,13\}$ was left open in~\cite[Section~4]{MMO2022}.
We answer this question.

\begin{theorem}\label{thm:main}
Let $n\ge5$ be odd, let $C_n=v_0v_1\cdots v_{n-1}v_0$, and let $w^{*}$ be the total-weight function of $C_n$ with $w^{*}(v_0)=w^{*}(v_1v_2)=w^{*}(v_3)=1$ and $w^{*}(x)=0$ for every other vertex and edge $x$.
Then $a(C_n,w^{*})=1$.
In particular, $C_n\notin\FVE$, since $w^{*}(C_n)=3$.
\end{theorem}

\begin{corollary}\label{cor:cycles}
$C_n\in\FVE$ if and only if $n\in\{3,4\}$.
Consequently, $C_n\in(\FV\cap\FE)\setminus\FVE$ for every $n\in\{5,7,9,11,13\}$, and Conjecture~\ref{conj:MMO} is false.
\end{corollary}

\begin{proof}
We have $C_3,C_4\in\FVE$ by~\cite[Section~4]{MMO2022}.
If $n\ge6$ is even, then $C_n\notin\FE$~\cite[Section~4]{MMO2022}, and hence $C_n\notin\FVE$.
If $n\ge5$ is odd, then $C_n\notin\FVE$ by Theorem~\ref{thm:main}.
The rest follows from the characterization of the cycles in $\FV\cap\FE$ given above.
\end{proof}

For odd $n\ge5$, let $\alpha(n)$ be the largest constant $c$ such that $a(C_n,w)\ge c\,w(C_n)$ for every total-weight function $w$ of $C_n$.
By Theorem~\ref{thm:main}, $\alpha(n)\le1/3$.
We show that equality holds.

\begin{theorem}\label{thm:third}
Let $n\ge5$ be odd.
Then $a(C_n,w)\ge w(C_n)/3$ for every total-weight function $w$ of $C_n$.
Hence, by Theorem~\ref{thm:main}, $\alpha(n)=1/3$.
\end{theorem}

Thus, for odd $n\ge5$, Alice can guarantee at least $4/9$ of the total weight if all the weight is on the vertices~\cite[Theorem~2]{CKMSV2010}, and at least half of it if all the weight is on the edges~\cite[Section~1.2]{MMO2022}, but only one third of it in general.
The proof of Theorem~\ref{thm:third} compares three simple strategies of Alice against one fixed optimal strategy of Bob.
A similar idea, playing several games against an optimal strategy of Bob, appears in the proof of~\cite[Theorem~8]{MMO2022}.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Let $n\ge5$ be odd and $w=w^{*}$.
The indices of the vertices $v_i$ are taken modulo $n$.
Let $U=\{v_0,v_1,v_2,v_3\}$ and $X=\{v_4,\dots,v_{n-1}\}$.
Note that $|X|=n-4$ is odd.

No vertex of a cycle is a cut vertex, and the non-cut vertices of a path with at least two vertices are its two end vertices.
Hence, after the first move, the current graph is a path whose vertices are consecutive on $C_n$, and every later move removes an end vertex of this path.
Since neither $v_0$ nor $v_3$ is an end of the edge $v_1v_2$, every move gains $0$ or $1$, and a move gains $1$ if and only if it removes $v_0$ or $v_3$, or it removes one of $v_1$ and $v_2$ while the other one remains.
In particular, Alice gains $1$ by removing $v_0$ in her first move, and hence $a(C_n,w)\ge1$.
Since $w(C_n)=3$, it suffices to show that Bob can make two moves of gain $1$.
We use the following two facts.

\begin{itemize}
\item[(a)] Suppose that the current path is $u_1u_2\cdots u_\ell$ with $\ell\ge3$ odd, that Alice is to move, and that $u_2$ is the only element of positive weight of this path.
Then Bob can remove $u_2$: he removes $u_2$ if it is an end vertex, and otherwise the end vertex other than $u_1$.
Indeed, suppose that Alice is to move on a path $u_1u_2\cdots u_k$ with $k\ge3$ odd.
If she removes $u_1$, then $u_2$ becomes an end vertex, and Bob removes it.
If she removes $u_k$ and $k=3$, then the remaining path is $u_1u_2$, and Bob removes $u_2$.
If she removes $u_k$ and $k\ge5$, then Bob removes $u_{k-1}$, and Alice is to move on the path $u_1u_2\cdots u_{k-2}$, where $k-2\ge3$ is odd.
Hence $u_2$ is an internal vertex whenever Alice is to move.
Therefore she never removes it, and Bob removes it eventually.
By symmetry, the same holds if $u_{\ell-1}$ is the only element of positive weight.

\item[(b)] If Bob is to move and the current path is $v_0v_1v_2v_3$, then Bob has two moves of gain $1$: he removes $v_0$, and after Alice removes $v_1$ or $v_3$, he removes $v_3$ or $v_1$, respectively.
\end{itemize}

\noindent\emph{Case 1: Alice's first move removes a vertex of $U$.}
If Alice removes $v_0$, $v_1$, $v_2$, or $v_3$, then Bob removes $v_1$, $v_0$, $v_3$, or $v_2$, respectively.
Both moves gain $1$, and the remaining path is $v_2v_3\cdots v_{n-1}$ in the first two cases and $v_4\cdots v_{n-1}v_0v_1$ in the last two cases.
This path has $n-2$ vertices, an odd number at least $3$, Alice is to move, and its only element of positive weight is its second vertex from one end, namely $v_3$ or $v_0$.
By~(a), Bob has another move of gain $1$.

\noindent\emph{Case 2: Alice's first move removes a vertex of $X$.}
As long as no vertex of $U$ has been removed, the current path is $A\,v_0v_1v_2v_3\,B$, where $A$ and $B$ are sequences of vertices of $X$, possibly empty.
Let $p$ be the number of remaining vertices of $X$.
In this situation, Bob removes an end vertex in $X$ whenever $p>0$, which is possible since then $A$ or $B$ is nonempty.
After Alice's first move, Bob is to move and $p=n-5$ is even.
Until a vertex of $U$ is removed, every move removes a vertex of $X$, and hence $p$ is even whenever Bob is to move and odd whenever Alice is to move.

If $p=0$ when Bob is to move before any vertex of $U$ is removed (for $n=5$, this happens right after Alice's first move), then the current path is $v_0v_1v_2v_3$, and Bob has two moves of gain $1$ by~(b).
Otherwise, Alice is the first to remove a vertex of $U$, when $p$ is odd.
Since this vertex is an end vertex, it is $v_0$ with $A$ empty or $v_3$ with $B$ empty.
If it is $v_0$, then Bob removes $v_1$, both moves gain $1$, and the remaining path $v_2v_3B$ has $p+2$ vertices, an odd number at least $3$.
Since Alice is to move and $v_3$ is the only element of positive weight, Bob has another move of gain $1$ by~(a).
If it is $v_3$, then Bob removes $v_2$, and the same argument applies to the path $A\,v_0v_1$.

In both cases, Bob has two moves of gain $1$.
Hence $a(C_n,w)\le1$.\qed

\section{Proof of Theorem~\ref{thm:third}}\label{sec:third}

Let $n=2m+1$ with $m\ge2$, and let $w$ be a total-weight function of $C_n=v_0v_1\cdots v_{n-1}v_0$.
Let $e_j=v_jv_{j+1}$, where the indices are taken modulo $n$.
A vertex is \emph{gained} by the player who removes it, and an edge by the player who first removes one of its ends.
Thus the total gain of a player is the sum of the weights of the vertices and edges that he or she gains.

For an integer $j$, let $x_j=v_{2j}$ and $y_j=e_{2j}$.
Since $n$ is odd, every vertex is $x_j$ and every edge is $y_j$ for exactly one $j$ modulo $n$.
For an integer $b$, let
\[
   S(b)=\{x_b,x_{b+1},\dots,x_{b+m}\}\quad\text{and}\quad T(b)=\{y_b,y_{b+1},\dots,y_{b+m}\},
\]
and for a set $Z$ of vertices and edges, let $w(Z)$ be the sum of $w(z)$ over all $z\in Z$.
If $b_1\le b_2\le b_3\le b_1+n$ are integers such that $b_2-b_1$, $b_3-b_2$, and $b_1+n-b_3$ are at most $m+1$, then the union of the sets $\{b,b+1,\dots,b+m\}$ for $b\in\{b_1,b_2,b_3\}$ contains the integers $b_1,b_1+1,\dots,b_1+n-1$, and hence
\begin{equation}\label{eq:cover}
   S(b_1)\cup S(b_2)\cup S(b_3)=V(C_n)\quad\text{and}\quad T(b_1)\cup T(b_2)\cup T(b_3)=E(C_n).
\end{equation}

Since the game is finite, has perfect information, and the gains of Alice and Bob add up to $w(C_n)$, backward induction shows that Bob has a strategy $\sigma$ such that Alice gains at most $a(C_n,w)$ against $\sigma$, whatever she does.
We fix such a strategy $\sigma$.
For an integer $i$, let $\tau_i$ be the following strategy of Alice.
She first removes $x_i=v_{2i}$.
Then the current path is $v_{2i+1}v_{2i+2}\cdots v_{2i+2m}$, and we divide its vertices into the pairs $B_r=\{v_{2i+2r-1},v_{2i+2r}\}$ for $1\le r\le m$.
After each move of Bob, Alice removes the other vertex of the pair that contains the vertex just removed by Bob.
This is always possible.
Indeed, by induction, whenever Bob is to move, the vertex set of the current path is $B_s\cup B_{s+1}\cup\dots\cup B_{s'}$ for some $s\le s'$.
Thus Bob removes $v_{2i+2s-1}$ or $v_{2i+2s'}$, and then $v_{2i+2s}$ or $v_{2i+2s'-1}$, respectively, is an end vertex.

\begin{claim}
If Alice plays $\tau_i$ against $\sigma$, then the elements gained by Alice are exactly those in $S(h)\cup T(i)$ for some integer $h$ with $i-m\le h\le i$.
\end{claim}

\begin{proof}[Proof of Claim]
The pairs are removed from the two ends of the sequence $B_1,B_2,\dots,B_m$.
Hence there is $t\in\{0,1,\dots,m\}$ such that Bob removes $v_{2i+2r-1}$ and Alice removes $v_{2i+2r}=x_{i+r}$ for $1\le r\le t$, and Bob removes $v_{2i+2r}$ and Alice removes $v_{2i+2r-1}=x_{i+r-m-1}$ for $t<r\le m$, where we use $2i+2r-1=2(i+r-m-1)+n$.
Together with $x_i$, Alice removes exactly the vertices in $S(h)$, where $h=i-m+t$.
For $1\le r\le m$, Bob gains the edge $v_{2i+2r-1}v_{2i+2r}$, since he removes a vertex of $B_r$ while the other one remains.
Alice gains $e_{2i-1}=y_{i+m}$ and $e_{2i}=y_i$ in her first move.
For $1\le r\le m-1$, she also gains the edge $e_{2i+2r}=y_{i+r}$, which joins $B_r$ and $B_{r+1}$.
Indeed, if $B_r$ is removed before $B_{r+1}$, then Bob removes $v_{2i+2r-1}$ and she removes $v_{2i+2r}$ while $v_{2i+2r+1}$ remains; otherwise Bob removes $v_{2i+2r+2}$ and she removes $v_{2i+2r+1}$ while $v_{2i+2r}$ remains.
Hence Alice gains exactly the edges in $T(i)$.
\end{proof}

Since $\tau_{i+n}=\tau_i$ and $S(h+n)=S(h)$, we can choose $h=h(i)$ in the Claim for every integer $i$ in such a way that $h(i+n)=h(i)+n$.
Then Alice gains $w(S(h(i)))+w(T(i))$ when she plays $\tau_i$ against $\sigma$.
Since $i-m\le h(i)\le i$, we have $|h(i+1)-h(i)|\le m+1$ for every integer $i$.
For an integer $j$, let $c_j=h(j+m)-h(j)$ and $c'_j=h(j+m+1)-h(j)$.
Then $0\le c_j\le 2m$, $1\le c'_j\le n$, and
\begin{equation}\label{eq:anti}
   c'_{j+m}=h(j+n)-h(j+m)=n-c_j.
\end{equation}

We show that $\min\{c_j,c'_j\}\le m+1$ and $\max\{c_j,c'_j\}\ge m$ for some integer $j$.
Suppose not.
Then, for every integer $j$, either $c_j,c'_j\le m-1$ or $c_j,c'_j\ge m+2$; we say that $j$ is \emph{low} in the first case and \emph{high} in the second case.
By~\eqref{eq:anti}, exactly one of $j$ and $j+m$ is low.
Hence $j$ and $j+2m$ are both low or both high.
Since $j+2m=(j-1)+n$ and since $c_j$ and $c'_j$ depend only on $j$ modulo $n$, the integers $j$ and $j-1$ are both low or both high for every $j$.
Thus all integers are low or all are high, a contradiction.

Now fix an integer $j$ with $\min\{c_j,c'_j\}\le m+1$ and $\max\{c_j,c'_j\}\ge m$, and let $\delta=\min\{c_j,c'_j\}$ and $\delta'=\max\{c_j,c'_j\}$.
Then $\{h(j+m),h(j+m+1)\}=\{h(j)+\delta,h(j)+\delta'\}$ and $0\le\delta\le\delta'\le n$.
Moreover, $\delta\le m+1$, $\delta'-\delta=|h(j+m+1)-h(j+m)|\le m+1$, and $n-\delta'\le m+1$.
By applying \eqref{eq:cover} to $(b_1,b_2,b_3)=(h(j),h(j)+\delta,h(j)+\delta')$ and to $(b_1,b_2,b_3)=(j,j+m,j+m+1)$, we see that
\[
   \bigcup_{i\in I}S(h(i))=V(C_n)\quad\text{and}\quad\bigcup_{i\in I}T(i)=E(C_n),
   \qquad\text{where }I=\{j,j+m,j+m+1\}.
\]
Hence, if Alice plays $\tau_i$ against $\sigma$ for each $i\in I$ in three separate games, then her gains in these games add up to $\sum_{i\in I}\bigl(w(S(h(i)))+w(T(i))\bigr)\ge w(C_n)$, since all weights are nonnegative.
As she gains at most $a(C_n,w)$ in each of these games, we obtain $3a(C_n,w)\ge w(C_n)$.\qed

\section{Concluding remarks}\label{sec:concl}

The parity of $n$ is essential in Theorem~\ref{thm:main}.
For even $n\ge6$ and $w^{*}$ defined by the same formula, Alice can guarantee a gain of $2$, that is, $a(C_n,w^{*})\ge2$.
Indeed, she first removes a vertex of $X$.
Then $p=n-5$ is odd, and as long as no vertex of $U$ has been removed, $p$ is odd whenever Bob is to move and even whenever Alice is to move.
Hence Alice can play as Bob does in Case~2, with the roles of the players exchanged.

The parity of $n$ is also essential in Theorem~\ref{thm:third}.
Let $n\ge4$ be even, and let $w(v_jv_{j+1})=1$ for even $j$ and $w(x)=0$ for every other element $x$ of $C_n$.
Then $w(C_n)=n/2$, and Alice gains $1$ in her first move.
After that, the current path has an even number of edges, its edges alternate between weight $1$ and weight $0$, and hence exactly one of the two edges at the ends of the path has weight $1$.
Bob first removes the end vertex of the path that is incident to this edge, and after each move of Alice, he removes the new end vertex on the side where Alice has just moved.
In this way, Bob gains all the remaining edges of weight $1$.
Hence $a(C_n,w)=1=(2/n)\,w(C_n)$.
In particular, the bound in Theorem~\ref{thm:third} fails for every even $n\ge8$.
On the other hand, for even $n$ and every total-weight function $w$ of $C_n$, Alice can guarantee half of the total weight of the vertices, since $g(n)=1/2$, and $2/n$ of the total weight of the edges, by first removing a vertex whose two incident edges have the largest total weight.
Taking the average of these two bounds with weights $4/(n+4)$ and $n/(n+4)$, we obtain $a(C_n,w)\ge2w(C_n)/(n+4)$.
It would be interesting to determine the best possible constant for even $n$.

Alice can always gain the largest weight of an element $x$ of $C_n$ by removing $x$ itself or an end vertex of $x$ in her first move.
Hence Alice wins on $(C_n,w)$ whenever at most two elements have positive weight.
Therefore, for odd $n\ge5$, $w^{*}$ has the smallest possible number of elements of positive weight among the total-weight functions of $C_n$ for which Alice loses.

By Corollary~\ref{cor:cycles}, the only cycles in $\FVE$ are $C_3$ and $C_4$.
It remains open to characterize the graphs in $\FVE$ and to find other graphs in $(\FV\cap\FE)\setminus\FVE$.
If $G\in\FV\cap\FE$, then Alice can guarantee half of the total weight of the vertices, and also half of that of the edges, by playing as in the games with only the vertex weights and with only the edge weights, respectively.
Hence $a(G,w)\ge w(G)/4$ for every total-weight function $w$ of $G$.
We do not know whether $1/4$ can be replaced by $1/3$, which would be best possible by Theorem~\ref{thm:main}.

The proof of Theorem~\ref{thm:third} gives no explicit strategy for Alice, since which of $\tau_j$, $\tau_{j+m}$, and $\tau_{j+m+1}$ is good depends on $\sigma$.
It would be interesting to find a simple strategy for Alice that guarantees $w(C_n)/3$, and to determine all total-weight functions $w$ with $a(C_n,w)=w(C_n)/3$.

\section*{Acknowledgments}

Yoshio Sano was supported by JSPS KAKENHI Grant Number JP23K03194 and MEXT Supporting Pioneering Research through AI for 1,000 Discovery challenges Program (SPReAD) Japan Grant Number JPMXP1726292712.

\section*{Declaration of generative AI use}

Anthropic Claude was used to assist with preparing an initial draft.
The authors subsequently revised the manuscript and take full responsibility for its final content.

\end{document}